\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[left=1.01in,right=1.01in,top=.86in,bottom=.88in]{geometry}
\usepackage{float,graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Spatial curvature and complex zeros of a mean-force Hamiltonian},pdfauthor={Mark Gladden – Astra 6.2},pdfsubject={Mathematical physics}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\A}{\mathcal A}
\newcommand{\id}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\title{Spatial curvature and complex zeros of a mean-force Hamiltonian}
\author{Mark Gladden -- Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We couple a zero-energy ancillary spin to one bounded lattice observable. Tracing out the spin averages two Gibbs weights with opposite contact couplings. For real coupling the reduced state changes by at most a constant times the coupling squared in trace norm, uniformly in volume. Its logarithm behaves differently. In the two-dimensional transverse-field Ising model at sufficiently large fixed inverse temperature, the quadratic coefficient of the mean-force correction has diverging operator-norm distance from every fixed contact-ball algebra. This remains true along a sequence of growing balls. The proof uses Cao's commutator moments and compares two states with the same marginal on the ball. We also bound the distance to the nearest complex zero of the reduced Gibbs determinant using the mean curvature and the tracial mean energy above the ground state. Along a sequence of Ising boxes these zeros approach zero coupling inside a common disk where the normalized state is holomorphic in trace norm. Neither result proves delocalization at fixed nonzero real coupling or a real thermodynamic transition.
\end{abstract}

\section{A one-spin contact}\label{s:intro}
Consider a thermal spin lattice observed after the single spin coupled to its origin has been discarded. If the contact observable commutes with the lattice Hamiltonian, the new effective Hamiltonian differs from the old one by a function of that observable alone. The correction therefore belongs to the contact algebra and can even be a scalar. What can fail if the lattice is quantum mechanical and the two operators do not commute?

Let \(H=H^*\) act on a finite-dimensional system of dimension \(d\). Adjoin a qubit of zero bare energy and give the joint system Hamiltonian \(H\otimes\id+gV\otimes Z\), where \(V=V^*\), \(\norm V\le v\), \(v>0\), and \(Z\) is the Pauli matrix. The partial trace of the joint Gibbs weight at inverse temperature \(\beta>0\), divided by the free qubit partition function, is
\begin{equation}\label{eq:contact}
 M(g)=\tfrac12\big(e^{-\beta(H+gV)}+e^{-\beta(H-gV)}\big).
\end{equation}
Write \(Z(g)=\Tr M(g)\), \(\rho(g)=M(g)/Z(g)\), and \(\sigma=\rho(0)\). For real \(g\) both summands are strictly positive. The exact Hamiltonian of mean force \(K(g)=-\beta^{-1}\log M(g)\) has \(K(0)=H\). We study the sign convention
\begin{equation}\label{eq:def}
 D(g)=H-K(g)=g^2 Q+O(g^4),\qquad C=\tau Q,\qquad \tau=d^{-1}\Tr .
\end{equation}
Throughout, curvature means the coefficient \(Q=D''(0)/2\), not the second derivative itself. The Taylor remainder is for each finite system, with no uniform constant assumed. When \([H,V]=0\), \(\beta D(g)=\log\cosh(\beta gV)\). In general even the spatial behavior of \(Q\) changes.

In a tensor-product spin system write \(\A_R=\mathcal B(\mathcal H_R)\otimes \id_{R^c}\). Distance to this algebra means operator-norm distance to all its elements. For self-adjoint target operators, taking the Hermitian part of an approximant cannot increase the distance. Arbitrary scalar shifts and local counterterms of arbitrary size are allowed. Our example uses centered open square boxes \(\Lambda\) of the square lattice, with the origin fixed in the interior. The uniformly bounded interactions and the contact are
\begin{equation}\label{eq:ising}
 H_\Lambda=-J\sum_{\langle i,j\rangle\subset\Lambda}Z_i Z_j
             -h_X\sum_{i\in\Lambda}X_i,\qquad V=Z_0,\qquad J,h_X>0.
\end{equation}
Here \(v=1\). It is the local interaction strengths, not \(\norm{H_\Lambda}\), that are uniformly bounded.

\begin{theorem}\label{th:main}
For the family \eqref{eq:ising} there is a finite \(\beta_0\) such that for each fixed \(\beta>\beta_0\):
\begin{enumerate}
\item For every fixed contact ball \(R\), \(\dist(Q_\Lambda,\A_R)\to\infty\) as the boxes exhaust the lattice. There also exist boxes of unbounded linear size and contact balls with radii growing to infinity, negligible compared to the box diameter, along which the distance diverges.
\item Along a sequence of these boxes, \(\det M_\Lambda(z)\) has zeros tending to \(0\) as a function of complex coupling \(z\). Yet \(Z(z)\ne0\) for \(\beta v|z|<\operatorname{arcosh}2\), and on every strictly smaller disk the holomorphic continuation of the normalized state is uniformly bounded in trace norm.
\end{enumerate}
\end{theorem}
The two assertions use the same input from Cao's operator-growth result \cite[Sec.~IV.C]{cao}. It concerns repeated commutators of a single Pauli matrix, not a Hamiltonian of mean force. Section~\ref{s:mom} turns that input into a large \emph{infinite-temperature} trace of \(Q\). Its expectation in the \emph{thermal} state stays bounded. In Section~\ref{s:twirl} we change that thermal state without changing anything observable on \(R\). The resulting difference of expectations detects precisely an error that no term supported in \(R\) can cancel. Section~\ref{s:zeros} uses the same large coefficient differently: a bounded real part for an analytic determinant logarithm on a large disk would forbid it. Finite-coupling diagnostics and explicit controls are given in Sections~\ref{s:finite} and~\ref{s:checks}.

\paragraph{Relation to earlier results.}
Timofeev and Trushechkin \cite{tt} derived general weak-coupling mean-force expansions. Burke, Nakerst and Haque \cite{bnh} investigated the spatial structure of boundary corrections through a high-temperature expansion and finite-chain calculations. Kuwahara \cite[Sec.~IV and Supplement S.X]{kuw} distinguishes locality of approximate effective Hamiltonians from locality of the exact logarithm and treats the finite-range one-dimensional case. Our obstruction is at fixed low temperature in two dimensions and is to a uniform expansion in the \emph{contact coupling}. Bouch's complex-time example \cite{bouch} and Cao's moments are about the dynamics of a local operator in the unchanged bulk. The zeros below are instead zeros in a contact parameter after eliminating one qubit. The distinction between trace norm and stronger modular regularity is already explicit in quantum information geometry \cite{streater}. No failure of local recovery of Gibbs states, as studied in \cite{chen}, follows.

\section{Mean curvature as a sum of local moments}\label{s:mom}
Operator concavity of \(\log\) applied to the positive matrices in \eqref{eq:contact} gives \(\log M(g)\ge -\beta H\). Thus \(D(g)\ge0\) for real \(g\). The matrix logarithm near \(M(0)>0\) and the evenness of \(M\) give the Taylor expansion \eqref{eq:def}, so \(Q\ge0\).

\begin{proposition}\label{p:mom}
In any orthonormal eigenbasis of \(H\), set \(\Delta_{mk}=E_m-E_k\). Then
\begin{align}
 Q_{mm}&=\beta^{-1}\sum_k |V_{mk}|^2 f_\beta(\Delta_{mk}),\qquad
 f_\beta(t)=\int_0^\beta(\beta-u)e^{ut}\,du, \label{eq:diag}\\
 C&=\frac1\beta\int_0^\beta(\beta-u)T(u)\,du
   =\sum_{n\ge0}\frac{\beta^{2n+1}\mu_{2n}}{(2n+2)!},
 \qquad \mu_{2n}=\norm{\ad_H^{n}(V)}_{2,\tau}^2, \label{eq:mu}\\
 T(u)&=\norm{e^{uH/2}V e^{-uH/2}}_{2,\tau}^2,\qquad
 \norm A_{2,\tau}^2=\tau(A^*A).
\end{align}
For a unit ground vector \(e_0\), \(0\le\langle e_0,Qe_0\rangle\le\beta v^2/2\). In particular \(\inf_{c\in\mathbb R}\norm{Q-c\id}\ge(C-\beta v^2/2)/2\).
\end{proposition}
\begin{proof}
Expand each exponential in its time-ordered series in \(g\). Their odd coefficients cancel \emph{before} the logarithm is taken. Write \(M_2\) for the second coefficient. Its \(mm\) entry divided by \(p_m=e^{-\beta E_m}\) is
\[
 \sum_k|V_{mk}|^2\int_0^\beta ds\int_0^s dt\,e^{(s-t)\Delta_{mk}}
 =\sum_k|V_{mk}|^2 f_\beta(\Delta_{mk}).
\]
The differential of \(\log\) at \(\mathrm{diag}(p_m)\) acts on a diagonal entry by division by \(p_m\), including repeated eigenvalues. This follows directly by differentiating the resolvent integral for the logarithm. There is no squared first-derivative term. This proves \eqref{eq:diag}, where \(f_\beta(t)=(e^{\beta t}-1-\beta t)/t^2\) for \(t\ne0\) and \(f_\beta(0)=\beta^2/2\).

Averaging gives the integral in \eqref{eq:mu} since \(T(u)=d^{-1}\sum_{mk}|V_{mk}|^2e^{u\Delta_{mk}}\). Interchanging \(m,k\) shows this is even. The coefficient of \(u^{2n}/(2n)!\) is the sum of \(|V_{mk}|^2\Delta_{mk}^{2n}/d\), namely \(\mu_{2n}\). Finite dimension justifies termwise integration and every term in the integrated series is nonnegative. Choose the eigenbasis with \(e_0\) first. For \(m=0\) all \(\Delta_{0k}\le0\), hence \(f_\beta(\Delta_{0k})\le\beta^2/2\); \(\sum_k|V_{0k}|^2\le v^2\). The spectral range of \(Q\) is at least \(C-\langle e_0,Qe_0\rangle\) and half that range is its distance to the scalars.
\end{proof}

\paragraph{The imported growth estimate.}
For \eqref{eq:ising} on the infinite square lattice, let \(\mu_{2n}^{\infty}\) denote the stabilized local commutator moment. The input from \cite[Sec.~IV.C, following (32)]{cao} is the existence of \(a>0\) and arbitrarily large integers \(n\) such that
\begin{equation}\label{eq:cao}
                 \mu_{2n}^{\infty}\ge(an)^{2n}.
\end{equation}
Cao takes \(J=h_X=1\) and \(V=Z_0\). In the positive Pauli-path expansion, replacing the unit couplings by \(J,h_X>0\) multiplies each length-\(2n\) path weight by at least \(\min(J,h_X)^{2n}\); the constant changes. Reversing the overall sign of \(H\) does not change an even moment. We use the subsequence estimate, not a pointwise high-frequency spectral-density bound or a numerical threshold for a physical transition.

In an open box containing the graph ball of radius \(n+1\) about the origin, \(\ad_{H_\Lambda}^n(V)\) agrees with the infinite-lattice commutator tensored with identities outside its support. Indeed, a term in the next commutator must meet the current support and can add at most one lattice step. Normalized Hilbert--Schmidt norm is unchanged by extending by identities. Take \(q=a\beta e/2>1\). The single \(n\)-term of \eqref{eq:mu} and Stirling's inequalities then give, throughout all such boxes for \(n\) in \eqref{eq:cao},
\begin{equation}\label{eq:rate}
 C_\Lambda\ge \frac{\beta^{2n+1}(an)^{2n}}{(2n+2)!}
              \ge c_\beta n^{-5/2}q^{2n}.
\end{equation}
Here \(c_\beta>0\) is independent of \(n\) and the box for the fixed model. To exceed any target, first choose one suitable \(n\), then enlarge the box to accommodate that \(n\). This proves divergence along the whole exhaustion, without requiring uniform convergence of the moment series or monotonicity in the box size. Alternatively, divergence of \(T_\Lambda(u_0)\) for one fixed \(0<u_0<\beta\) suffices: \(T_\Lambda(u)\) is nondecreasing on \(u\ge0\) by its nonnegative even series. For example, in a different lattice model Bouch bounds a Pauli-string coefficient from below at imaginary time \cite[Sec.~7, (7.10)--(7.11)]{bouch}. The Pauli strings are orthonormal for the normalized trace, so the magnitude of that coefficient bounds $\sqrt{T_\Lambda(u_0)}$ from below when the evolution time is $-iu_0/2$.

\section{A spatial witness from two states with one marginal}\label{s:twirl}
The trace \(\tau Q\) can grow either because the operator spreads out or because a coefficient inside a small ball grows. To distinguish the two, we need a functional annihilating the whole local algebra. Figure~\ref{fig:twirl} shows the two states used for that purpose. We first bound the thermal expectation and then the smallest eigenvalue of their shared marginal.
\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/contact-twirl.pdf}
\caption{The contact-ball witness (schematic). The marked ball \(R\) is the same in both states. The twirl replaces its complement by \(\id_{R^c}/d_{R^c}\) and removes correlations across the cut, leaving expectations on \(\A_R\) unchanged. Lattice edges remain in both panels: they show geometry, not measured correlations. Open sites mark the maximally mixed complement.}\label{fig:twirl}
\end{figure}

\begin{lemma}\label{lem:thermal}
For real \(g\), with \(L(g)=\beta^{-1}\log\cosh(\beta|g|v)\),
\begin{equation}\label{eq:gibbs}
0\le\Tr(\sigma D(g))\le L(g)\le\tfrac12\beta g^2v^2,\qquad
0\le\Tr(\sigma Q)\le\tfrac12\beta v^2.
\end{equation}
\end{lemma}
\begin{proof}
Positivity of the relative entropy \(S(\sigma\Vert\rho(g))\) reads
\[
 0\le \Tr[\sigma(\log\sigma-\log\rho(g))]
    =\log\!\left(Z(g)/Z(0)\right)-\beta\Tr(\sigma D(g)).
\]
We give the coefficient estimate at complex \(z\) since we also need it for the state. An order-\(k\) Dyson integrand for \(e^{-\beta(H+zV)}\), with the scalar \((-z)^k\) removed, is \(e^{-s_0H}V e^{-s_1H}\cdots V e^{-s_kH}\), where \(s_i\ge0\), \(\sum_i s_i=\beta\). Use Schatten exponents \(p_i=\beta/s_i\) for the positive factors, with \(p_i=\infty\) when \(s_i=0\), and operator norm for \(V\). Since \(\norm{e^{-s_iH}}_{p_i}=Z(0)^{s_i/\beta}\), Schatten H\"older bounds the trace norm of the product by \(Z(0)v^k\). The ordered simplex has volume \(\beta^k/k!\). The odd coefficients in \(M\) cancel, giving
\begin{equation}\label{eq:dyson}
 \norm{M(z)-M(0)}_1/Z(0)\le\cosh(\beta v|z|)-1.
\end{equation}
Taking traces gives \(Z(g)/Z(0)\le\cosh(\beta v|g|)\). Integrating \(\tanh x\le x\) on \(x\ge0\) gives \(\log\cosh x\le x^2/2\). Divide by \(g^2\) at fixed volume and pass to zero to bound the curvature.
\end{proof}

\begin{lemma}\label{lem:faith}
Split \(H=\id_R\otimes H_{\mathrm{o}}+T_R\), with \(H_{\mathrm{o}}\) on the complement and \(b_R=\norm{T_R}\). If \(d_R=\dim\mathcal H_R\) and \(\sigma_R=\Tr_{R^c}\sigma\), then
\begin{equation}\label{eq:faith}
 \alpha_R:=d_R\lambda_{\min}(\sigma_R)\ge e^{-2\beta b_R}.
\end{equation}
\end{lemma}
\begin{proof}
Take a unit vector \(\psi\) on \(R\) and an eigenbasis \(k\) of \(H_{\mathrm{o}}\), of eigenvalues \(e_k\). Scalar Jensen in each product vector gives
\[
 \sum_k\langle\psi,k|e^{-\beta H}|\psi,k\rangle
 \ \ge\sum_k e^{-\beta\langle\psi,k|H|\psi,k\rangle}
 \ \ge e^{-\beta b_R}\sum_k e^{-\beta e_k}.
\]
Min--max bounds the shift of each eigenvalue of \(\id_R\otimes H_{\mathrm{o}}\) by \(b_R\). Hence \(Z(0)\le d_R e^{\beta b_R}\sum_k e^{-\beta e_k}\). Dividing proves the claim without applying operator monotonicity to the exponential. In a bounded finite-range interaction take \(T_R\) to be the sum of the terms meeting \(R\). In \eqref{eq:ising} its norm is bounded by \((4J+h_X)|R|\).
\end{proof}

\begin{theorem}[Contact-ball witness]\label{th:twirl}
Let \([x]_+=\max(0,x)\). In every finite system with the above decomposition,
\begin{align}
 \dist(D(g),\A_R)&\ge\tfrac12[\alpha_R\,\tau D(g)-L(g)]_+,
       &&g\in\mathbb R,\label{eq:twD}\\
 \dist(Q,\A_R)&\ge\tfrac12[\alpha_R\, C-\beta v^2/2]_+.\label{eq:twQ}
\end{align}
In either inequality \(\alpha_R\) may be replaced by \(e^{-2\beta b_R}\).
\end{theorem}
\begin{proof}
Average \(\sigma\) over unitary conjugation on \(R^c\) with normalized Haar measure. The result
\(\theta_R=\sigma_R\otimes \id_{R^c}/d_{R^c}\) has marginal \(\sigma_R\) and satisfies \(\theta_R\ge\alpha_R\id/d\). For every positive \(Y\), \(\Tr(\theta_RY)\ge\alpha_R\tau Y\), by taking the trace of \(Y^{1/2}(\theta_R-\alpha_R\id/d)Y^{1/2}\). For self-adjoint \(B\in\A_R\), the common marginal gives \(\Tr[(\theta_R-\sigma)B]=0\). Thus
\[
 \alpha_R\tau Y-\Tr(\sigma Y)
 \le \Tr[(\theta_R-\sigma)(Y-B)]
 \le \norm{\theta_R-\sigma}_1\norm{Y-B}
 \le 2\norm{Y-B}.
\]
Apply this first to \(D(g)\), then to \(Q\), using Lemma~\ref{lem:thermal}. Taking the infimum over self-adjoint \(B\) suffices by the Hermitian-part observation in Section~\ref{s:intro}. No restriction on \(\norm B\) was needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}(1)]
For fixed \(R\), Lemma~\ref{lem:faith} bounds \(\alpha_R\) away from zero uniformly in the outer box. Equation~\eqref{eq:twQ} and \(C_\Lambda\to\infty\) prove the fixed-ball assertion. On the sequence in \eqref{eq:rate} choose centered boxes of linear size proportional to \(n\) containing the required commutator supports, and balls of radii \(r_n=\lfloor n^{1/3}\rfloor\). Then \(b_R=O(n^{2/3})\), while \(\log C_\Lambda\ge2n\log q-O(\log n)\). Thus \(\alpha_R C_\Lambda\to\infty\) even for these growing radii.
\end{proof}

\section{Complex coupling and zeros of the determinant}\label{s:zeros}
For complex \(z\), \(M(z)\) and \(Z(z)=\Tr M(z)\) are even entire functions (matrix- and scalar-valued, respectively). By \eqref{eq:dyson}, for \(x=\beta v|z|<\operatorname{arcosh}2\),
\begin{equation}\label{eq:disk}
 |Z(z)|\ge Z(0)(2-\cosh x)>0,\qquad
 \norm{\rho(z)}_1\le\frac{\cosh x}{2-\cosh x}.
\end{equation}
Thus \(\rho(z)=M(z)/Z(z)\) is holomorphic on a volume-independent disk. At nonreal arguments the state denotes its continuation and need not be positive.

On the real axis the state obeys the global bound
\begin{equation}\label{eq:realstate}
 \norm{\rho(g)-\sigma}_1\le\min\{2,3\beta^2v^2g^2\}.
\end{equation}
For this, write \(F(g)\) for the full Gibbs matrix and \(P=\Tr F\). The same simplex bound at any \emph{real} \(g\), with perturbation \(V\otimes Z\), gives \(\norm{F^{(k)}}_1/P\le(\beta v)^k\) for \(k=1,2\), and \(|P^{(k)}|/P\le(\beta v)^k\). Differentiating \(F/P\) twice and using \(\norm{F/P}_1=1\) bounds the second derivative by \(6\beta^2v^2\). Partial trace is trace-norm contractive on these Hermitian derivatives. The first derivative of \(\rho\) vanishes at zero by evenness. Taylor's integral formula gives \eqref{eq:realstate}. It controls bounded observables but does not establish spatial decay of their response.

\begin{theorem}[A zero forced by curvature]\label{th:zero}
Let \(h=\tau H-\min\operatorname{spec}H\). If \(C=\tau Q>0\), the entire function \(\det M(z)\) has a zero. The distance \(r_{\det}\) to its nearest zero satisfies
\begin{equation}\label{eq:r}
 r_{\det}\le\frac{v+\sqrt{v^2+2Ch}}{C}.
\end{equation}
\end{theorem}
\begin{proof}
Shift \(H\) by its lowest eigenvalue. This leaves \(Q\) unchanged, multiplies \(M\) by a nonzero constant, and gives \(H\ge0\), \(\tau H=h\). For the generator \(G_\pm=-(H\pm zV)\), its Hermitian part is at most \(v|z|\id\). Differentiating \(\norm{e^{sG_\pm}\xi}^2\) gives an upper derivative bound \(2v|z|\norm{e^{sG_\pm}\xi}^2\). At \(s=\beta\) this proves \(\norm{M(z)}\le e^{\beta v|z|}\).

If \(\det M\ne0\) for \(|z|<R\), choose the scalar holomorphic logarithm
\[
 f(z)=d^{-1}\operatorname{Log}\!\big(\det M(z)/\det M(0)\big),\qquad f(0)=0 .
\]
This uses simple connectedness and does not assume a matrix logarithm on the disk. Taking the trace of the local real logarithm in \eqref{eq:def} identifies the \(z^2\)-coefficient of \(f\) with \(\beta C\). The determinant bound \(|\det M|\le\norm{M}^d\) and \(\det M(0)=e^{-\beta d h}\) yield \(\Re f\le B:=\beta(h+vR)\).

For completeness, \(G=B-f\) has nonnegative real part and \(G(0)=B\). On \(|z|=s<R\) its coefficient \(G_k\), for \(k\ge1\), satisfies \(s^kG_k=2\int_0^{2\pi}\Re G(se^{it})e^{-ikt}\,dt/(2\pi)\). Positivity and the mean-value identity give \(|G_k|s^k\le2B\), the classical Carath\'eodory coefficient estimate. For \(k=2\) and \(s\uparrow R\), this gives \(CR^2\le2(h+vR)\). If there were no zero, the inequality would hold for every \(R>0\). Since \(C>0\), it fails for sufficiently large \(R\); a zero therefore exists. Taking \(R\) up to the nearest one and solving the quadratic inequality gives \eqref{eq:r}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}(2)]
On the boxes with linear size proportional to \(n\) in \eqref{eq:rate}, \(h_\Lambda=O(n^2)\) by the interaction bound. Equation~\eqref{eq:r} gives \(r_{\det}=O(n^{9/4}q^{-n})\). Eventually a nearest zero lies inside \eqref{eq:disk}, where \(\rho(z)\) is holomorphic and has trace one, but its value is rank-deficient. No logarithm of \(M(z)\) or of \(\rho(z)\) can extend holomorphically through it: every matrix exponential is invertible. A holomorphic, nowhere-vanishing scalar normalization cannot remove this rank loss.
\end{proof}

The coefficient estimate is a standard complex-analysis tool. Its use here distinguishes an actual zero from the mere absence of a uniform perturbative estimate. The independent complex variable is the contact coupling, not time or inverse temperature. The theorem does not locate the zeros on the imaginary axis. By strict positivity in \eqref{eq:contact}, none is real at finite volume.

\section{What can be tested at fixed real coupling?}\label{s:finite}
The witness \eqref{eq:twD} is valid at real \(g\). Its trace input admits an expression in terms of the established Jensen--Bregman LogDet divergence, also called the \(S\)-divergence~\cite{sra}. For \(A=e^{-\beta(H+gV)}\), \(B=e^{-\beta(H-gV)}\), let \(\lambda_j\) be the eigenvalues of \(A^{-1/2}BA^{-1/2}\). Then
\begin{align}
 \beta d\,\tau D(g)
 &=\log\det\big((A+B)/2\big)-\tfrac12(\log\det A+\log\det B)
   =\delta_S^2(A,B),\label{eq:sdiv}\\
 \tau D(g)&=\frac1{\beta d}\sum_{j=1}^d
                  \log\cosh\big(\tfrac12\log\lambda_j\big).\label{eq:spe}
\end{align}
Indeed the average of the two log determinants is \(-\beta\Tr H\). Factoring \(A^{1/2}\) on both sides of \(A+B\) leaves the summands \(\log((1+\lambda_j)/(2\sqrt{\lambda_j}))\). There is no new matrix divergence here. Growth of its \emph{normalized} value would give a spatial witness by \eqref{eq:twD}. An isolated large relative eigenvalue need not contribute much to the average.

There is also a norm alternative. Put \(\lambda_R=\lambda_{\min}(\sigma_R)\). If \(\norm{D(g)-B_R}\le\epsilon\), take \(B_R\) self-adjoint. Then \(P_R=B_R+\epsilon\id\) is positive and \(\Tr(\sigma P_R)\le L(g)+2\epsilon\). Regarding \(P_R\) as an operator on \(R\), \(\lambda_R\norm{P_R}\le\lambda_R\Tr_R P_R\le\Tr(\sigma P_R)\). Since \(\norm{D(g)}\le\norm{P_R}+2\epsilon\),
\begin{equation}\label{eq:norm}
 \dist(D(g),\A_R)\ge
 \frac{[\lambda_R\norm{D(g)}-L(g)]_+}{2+2\lambda_R}.
\end{equation}
This route allows rare high-norm sectors, even when the trace diagnostic is bounded. Neither it nor \eqref{eq:sdiv} proves growth at a fixed real coupling in the Ising model.

\paragraph{Two-level control.}
For \(H=EZ,\ V=X,\ E>0\), the reduced matrix is diagonal:
\[
  M(z)=\cosh(\beta u)\id-(E/u)\sinh(\beta u)Z,\qquad
  \det M(z)=1+\frac{z^2}{u^2}\sinh^2(\beta u),\quad u^2=E^2+z^2 .
\]
The quotients have their continuous values at \(u=0\). If \(\beta E>1\), the determinant along \(z=iy\) changes sign between \(y=0\) and \(y=E\), while the trace is positive on that segment. At large \(\beta E\) a small root has \(y\sim2Ee^{-\beta E}\). Indeed, setting \(y=(1\pm\delta)2Ee^{-\beta E}\) for fixed \(0<\delta<1\) gives limiting determinants \(1-(1\pm\delta)^2\) of opposite signs. Increasing \(E\) with the box size would violate the fixed local-strength hypothesis. Figure~\ref{fig:toy} compares the observed crossing to the two analytic radii. This example distinguishes rank loss from a partition zero. It does not prove the spatial theorem.
\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/two-level-radii.pdf}
\caption{Two-level control at \(\beta=1\). Filled circles show a numerical imaginary-axis crossing of \(\det M\). Open squares show the upper bound \eqref{eq:r} on the nearest zero anywhere in the complex plane. The dashed line marks the guaranteed trace-zero-free radius \(\operatorname{arcosh}2\) in \eqref{eq:disk}, a lower bound on the distance to any trace zero. The five energies are separate controls, not lattice sizes.}\label{fig:toy}
\end{figure}

\paragraph{A solvable nonlocal foil.}
Let \(H=\Delta\sum_{j=1}^{L} Z_j\), \(\Delta>0\), and let the bath flip all spins with amplitude \(\epsilon=e^{-\alpha L}\), \(\alpha>0\), through \(\big(\prod_j X_j\big)\otimes X_b\). On a pair of complementary configurations with energies \(E,-E\), \(E\ge0\), the bath sectors are \(EZ\pm\epsilon X\). For \(u=\sqrt{E^2+\epsilon^2}\), the weight of the bare \(+E\) configuration in \(M\) is
\[
 w_+=p e^{\beta u}+(1-p)e^{-\beta u},\qquad
 p=\frac{\epsilon^2}{2u(u+E)} .
\]
The other weight interchanges \(p\) and \(1-p\). For \(E=\Delta L\) and \(\beta\Delta>\alpha\), the first term dominates, giving
\[
 -\beta^{-1}\log w_+
 =-E+(2\alpha/\beta)L+(2/\beta)\log(2E)+o(1).
\]
For \(\beta\Delta<\alpha\) the correction on this pair instead tends to zero exponentially. In the former regime configurations agreeing on a fixed ball can have quite different corrections: compare the all-up configuration with one up on that ball but of total bare energy zero (even \(L\) large). On the latter pair \(D=\beta^{-1}\log\cosh(\beta\epsilon)\id\). Every observable on the ball has identical diagonal expectations in the two configurations, so half the difference bounds the optimized distance from below. This coupling has small norm yet flips every spin. It is \emph{not} finite range. A proposed reduction of a local ferromagnet to two configurations would require control of intermediate states; such a reduction is not used here.

\section{Finite-system checks}\label{s:checks}
The numbers in this section verify specific identities and their numerical conditioning. None is used to infer a thermodynamic limit. For Tables~\ref{tab:wit}--\ref{tab:roots}, Figure~\ref{fig:expect} and the real-coupling QR sweep, the Ising controls use open rectangles with \(J=h_X=1\), no longitudinal field, and \(V=Z\) at a corner. The infinite-volume moment argument instead fixes a bulk origin.

\paragraph{Curvature and the witness.}
We computed the full \(Q\) by a block-matrix exponential for the ordered second coefficient \(M_2\), followed by the Fr\'echet logarithm. In the energy basis the repeated diagonal blocks are \(-\beta(H-E_{\min})\), with \(-\beta V\) on the first block superdiagonal. The upper-right block of the exponential of this three-block matrix is the shifted \(M_2\). The divided difference of \(\log\) multiplies each entry, with the limiting derivative \(1/p\) at repeated populations. Numerically, energies within \(10^{-10}\) are treated as coincident for that divided difference. The trace can instead be calculated from \eqref{eq:diag} with no inverse Gibbs matrix. The two constructions agree in the small-system tests. For \(R\) the corner spin, Table~\ref{tab:wit} gives the bound using the actual \(\alpha_R\), and a sharper bound obtained without relaxing the dual pairing,
\[
 \frac{|\Tr[(\theta_R-\sigma)Q]|}{\norm{\theta_R-\sigma}_1}.
\]
Neither column computes the exact distance. For the two rows shown, the thermal expectation remains below \(\beta v^2/2=1\).
\begin{table}[H]
\centering
\caption{Lower bounds on distance of the curvature from the corner-spin algebra at \(\beta=2\).}\label{tab:wit}
\begin{tabular}{lrrrrr}\toprule
Rectangle & \(C\)& \(\Tr(\sigma Q)\)& \(\alpha_R\)& Bound \eqref{eq:twQ} & Dual pairing\\\midrule
\(1\times4\) & 5.52503 & 0.60707 & 0.21098 & 0.08283 & 1.42353\\
\(2\times2\) & 30.95750 & 0.76526 & 0.44056 & 6.31927 & 12.74094\\\bottomrule
\end{tabular}
\end{table}
For the \(2\times2\) square at \(\beta=2\) and \(g=0.1\), the trace input is \(\tau D=0.1558611\), and the right side of \eqref{eq:twD} is \(0.0293658\). At \(g=0.3\) this lower bound is \(0.0588449\). These are single-volume spatial certificates, not a sequence at increasing radius. Figure~\ref{fig:expect} displays the two expectation values behind the witness for all six temperature and shape pairs.
\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/finite-witness.pdf}
\caption{Effect of twirling outside a single corner spin in two four-spin Ising rectangles (\(v=1\)). Each row compares \(\Tr(\sigma Q)\) with \(\Tr(\theta_R Q)\) for the same \(Q\). The triangle above each row marks the upper bound on the Gibbs expectation only. It does not bound the twirled expectation. The connectors compare the two states, not different temperatures.}\label{fig:expect}
\end{figure}

\paragraph{Complex rank loss.}
For these real symmetric spin matrices \(M(iy)=\Re e^{-\beta(H+iyV)}\) entrywise. After a double-precision search, we bracketed a sign change of the \emph{lowest eigenvalue} of this real symmetric matrix in 70-decimal arithmetic. Small determinant magnitude alone is unreliable near multiple zeros and no determinant sign change is required. In all four rows of Table~\ref{tab:roots}, a 64-step bisection produced bracket widths below \(1.1\cdot10^{-21}\) and absolute eigenvalue residuals below \(7\cdot10^{-24}\). The positive trace ratio was checked separately. These are numerical crossings, not outward-rounded interval certificates or determinations of the nearest zero anywhere in the complex plane.

\begin{table}[H]
\centering
\caption{Imaginary couplings at a numerical rank loss. Each is inside \(\beta |y|<\operatorname{arcosh}2\).}\label{tab:roots}
\begin{tabular}{lrrr}\toprule
Rectangle & \(\beta\)& \(y\) & \(Z(iy)/Z(0)\)\\\midrule
\(1\times4\) & 1 & 0.964047299714 & 0.653045920437\\
\(2\times2\) & 1 & 0.844934756352 & 0.711127559312\\
\(1\times4\) & 2 & 0.216854949358 & 0.943668562920\\
\(2\times2\) & 2 & 0.052858136955 & 0.995727360768\\\bottomrule
\end{tabular}
\end{table}

A separate 90-decimal two-level calculation used \(\beta=1\) and \(E=2,4,6,10,20\) and checked the root against \eqref{eq:r} and the nonvanishing trace against \eqref{eq:disk}. In twelve seeded dense complex Hermitian problems of dimension four, both trace-gap comparisons \eqref{eq:sdiv}--\eqref{eq:spe} had discrepancies below \(9\cdot10^{-16}\). The bound \(0\le\langle e_0,D(g)e_0\rangle\le |g|v\) was also checked: for its upper bound use \(\norm{M(g)}\le e^{-\beta(E_{\min}-|g|v)}\). A further 24 seeded systems on \(\mathbb C^2\otimes\mathbb C^3\) checked the trace-norm and partition bounds and local marginal estimate.

\paragraph{Fixed real \(g\).}
To test \eqref{eq:sdiv} without diagonalizing an ill-conditioned \(M\), form the two factors \(X_\pm=\exp[-\beta(H\pm gV-E_{\min})/2]\). A thin QR decomposition of \([X_+;X_-]/\sqrt2\), with triangular part \(U\), gives \(U^*U=e^{\beta E_{\min}}M(g)\), whence
\[
 \tau D(g)=\tau H-E_{\min}+\frac{2}{\beta d}\sum_i\log |U_{ii}|.
\]
This is an ordinary square-root factorization. Across seven rectangles, three couplings and four temperatures, 78 of 84 rows passed the heuristic filter (a factor condition estimate times machine epsilon below \(10^{-6}\)). The six rejected rows were all three couplings at \(\beta=2\) for \(2\times4\) and \(3\times3\). A separate direct check used the 57 rows with \(\lambda_{\min}(U^*U)>10^{-11}\lambda_{\max}(U^*U)\). Its largest discrepancy was below \(9.1\cdot10^{-9}\). Neither filter provides a certified error bound. At \(g=0.2,\ \beta=1.5\), the trace gaps on the \(1\times4,1\times6,1\times8\) chains were \(0.067695\) to the shown precision, and on \(2\times2,2\times3,2\times4,3\times3\) were respectively \(0.096928,0.098596,0.098623,0.100609\). The modest increase is compatible with bounded limits. Rectangles with different aspect ratios do not form a controlled extrapolation.

\paragraph{Countercontrols for large coefficients.}
In an independent \(2\times2\) open lattice of four spins use directed interactions \(Z_iX_j\) for each edge oriented right or down and a corner \(X\) probe. At \(\beta=0.8\) the block-matrix result for \(-Q\) agreed with the finite-difference quotient \((K(g)-H)/g^2\) to \(4.22\cdot10^{-4},1.06\cdot10^{-4},2.64\cdot10^{-5},4.22\cdot10^{-6}\) in norm at \(g=0.02,0.01,0.005,0.002\), respectively. The trace integral and sum agreed to \(1.2\cdot10^{-16}\). A directed eight-spin \emph{chain} at \(\beta=4\) already gives a diagonal range of order \(10^8\). Large coefficients alone cannot distinguish one from two dimensions at finite size. In a distinct \(2\times3\) Ising test, with longitudinal field \(-2\sum Z_i\) and a central-site \(Z\) probe, a 70-decimal spectral evaluation at \(\beta=2\) gave \(C=6{,}579{,}751{,}999.20819\) and diagonal range \(282{,}860{,}935{,}165.9664\). The diagonal range is evaluated in the chosen energy basis, not by optimizing over eigenvectors of \(Q\). Both numbers agree with double precision to relative error below \(4\cdot10^{-11}\). The precision check confirms the large number, not spatial delocalization at fixed \(g\).

Finally, remove the source corner of the directed model rather than coupling to its bulk. Its conserved corner \(Z\) gives the average \eqref{eq:contact} with \(V\) the sum of \(X\)'s on its outgoing neighbors. For the trace-preserving conditional expectation \(\mathcal E_r\) onto spins within distance \(r\) of the removed corner, \(t_r=\norm{D-\mathcal E_r D}\) bounds the optimized distance between \(t_r/2\) and \(t_r\), by contractivity. At \(\beta=g=1\), the ordered pairs \((t_3,t_4)\) were \((0.01273,0.00377)\), \((0.09139,0.02024)\) and \((0.20893,0.04013)\) for the \(1\times9,2\times5,3\times4\) rectangles before removal. Tails decrease within each example. In the corresponding \(\beta=2\) tests, the \(3\times4\) matrix log was excluded because the smallest eigenvalue failed the \(10^{-13}\) relative cutoff. Passing that filter is not a rigorous forward-error bound.

\section{The remaining real-coupling question}
A holomorphic continuation of \(D_\Lambda\) bounded uniformly in operator norm on a common disk would, by the Cauchy estimate, have uniformly bounded quadratic coefficients. Theorem~\ref{th:main} rules this out even after subtracting quadratic counterterms supported on any fixed contact ball. It does not rule out locality at each fixed real \(g\) with a nonuniform expansion at zero. The stronger question is whether for the fixed-strength local model there exist \(\beta<\infty\) and \(g_0>0\) such that at each fixed \(0<|g|<g_0\) a sequence of balls with \(r\to\infty\), \(r=o(\operatorname{diam}\Lambda)\), has \(\dist(D_\Lambda(g),\A_R)\) bounded below by a positive constant. That is open here. Imaginary-time growth alone cannot settle it: without bath averaging the logarithm of \(e^{-\beta(H+gV)}\) is exactly the local perturbation of \(-\beta H\). Neither the complex zeros nor the finite-size data imply a real phase transition or a failure of equilibrium state recovery. The mean-force Hamiltonian represents a state; it is not the microscopic generator of real-time signaling.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai research laboratory, selected the problems, substantially developed performant research and validation methods, and oversaw the work. GPT-6.1 Sol xhigh assisted with the original derivations, their extension, numerical checks and literature analysis. Astra 6.2 Ultra assisted with manuscript preparation and verification of the reported computations. Gemini Neon High provided an independent manuscript review. The results are presented with written proofs. Some parts of this contribution, but not all, have been checked and understood by a human. No human proof verification or formalization is claimed.

\end{document}